\documentclass[12pt,letterpaper]{article}
\usepackage[margin=.94in,top=.83in,bottom=.83in,headheight=14pt,headsep=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,microtype,fancyhdr,enumitem}
\definecolor{ink}{RGB}{25,68,83}
\usepackage[colorlinks,allcolors=ink,pdfauthor={},pdftitle={Predicting a central spin from a noisy cubic shell}]{hyperref}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newcommand{\F}{\mathbb F_2}\newcommand{\Z}{\mathbb Z}\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}\newcommand{\HH}{\mathsf H}\newcommand{\TV}{\mathrm{TV}}
\newcommand{\cat}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Predicting a central spin\\[2pt] from a noisy cubic shell\par}
\vspace{5pt}{\large The inverse-radius scale and the information in a ground-state word}
\end{center}
\begin{abstract}
A detector reads each boundary spin of a cube once. How weak can its correlation with the spin be before the center becomes unpredictable? In a selected low-temperature state of a three-dimensional two-check magnet, the squared detector bias needed for any fixed nontrivial prediction accuracy is of order the inverse radius. For a sufficiently small coefficient, even the joint law of the observations and the physical target, conditional on the thermal field, approaches independent fair signs in chi-square divergence. At any fixed positive coefficient in this regime, the observations nevertheless convey information proportional to the radius about their unknown ground-state word. In every predetermined linear basis for that word, the individual bit informations sum to only a bounded amount. We prove the converse using a two-scale count of rational-function relations, and achieve the opposite regime with a decoder on a single open face. The result brackets a scale; it does not identify a critical coefficient.
\end{abstract}
\section{The experiment and three questions}
Consider signs $S_v$ on the cubic lattice with the Hamiltonian, in a finite periodic box,
\[
 -J\sum_v \big(S_v S_{v+e_1}S_{v+e_2}
                  +S_v S_{v+e_1+e_2}S_{v+e_3}\big),\qquad J>0 .
\]
There is no field. Take the local Gibbs limit along periods $2^j-1$ at fixed, sufficiently large inverse temperature $\beta<\infty$, \emph{before} taking the observation radius to infinity. Write $F=\F(t)$ and
\[
 x=t,\qquad y=t+1,\qquad z=t^2+t+1=1+xy,\qquad M_{(i,j,k)}=x^iy^jz^k .
\]
In the selected limit $S_v=C(M_v)H_v$. Here $C$ is a Haar binary character: $C(f+g)=C(f)C(g)$, and on independent binary labels its values are independent fair signs. The stationary correction $H$ is independent of $C$, \emph{not} independent from site to site. Its mean is $m=\E H_0>0$ and $q=(1-m)/2$. Section~\ref{sec:gas} constructs this state and its needed mixing estimates.
\par For integer $R\ge1$, let $S=\{v:\|v\|_\infty=R\}$, $L=2R+1$, and $n=|S|=24R^2+2$. The target is $T=S_0=C(1)H_0$. The data are $Y=(C(M_v)H_v E_v)_{v\in S}$, where the $E_v$ are independent of everything else and of one another, with mean $\delta=1-2p\in[0,1]$. Set $\alpha=\delta^2$. Shared edges and corners are read once. We distinguish predicting $T$, testing $Y$ against fair noise, and learning the hidden word $B_S=(C(M_v))_{v\in S}$. These are different experiments on the same data.
\newpage
\section{Results}
Let $r_R(\alpha)=\inf_{d}\Prob(d(Y)\ne T)$, with no computational restriction. Write $U_n$ for $n$ independent fair signs. All entropies and informations are in nats. Set $C_0=192\mathrm e$ and $a=C_0\alpha L$.
\begin{thm}[Central prediction and output testing]\label{th:scale}
At every sufficiently low fixed positive temperature the following hold as $R\to\infty$, without arithmetic restrictions on $R$.
\begin{enumerate}
\item If $a\le a_0<1$ for a fixed $a_0$, then $0\le\tfrac12-r_R(\alpha)=O_{a_0}(L^{-1/2})$, and
\[
 \chi^2(P_{H,T,Y}\,\|\,P_H\otimes U_{n+1})\longrightarrow0.
\]
In fact the conditional divergence of $(T,Y)$ given $H$ is independent of the thermal pattern.
\item For a sufficiently large constant $C_1$, if $\alpha R\ge C_1$, then $r_R(\alpha)\to q$. Only the negative $y$ face is needed for achievability; the lower bound holds on the full shell. Hence for each $q<e<1/2$, the smallest $\alpha$ permitting risk at most $e$ is $\Theta_e(1/R)$ for large $R$.
\item For testing the shell alone, $\TV(P_Y,U_n)\to1$ if $\liminf\alpha R>2\log 2/(3m^2)$. This explicit sufficient coefficient is not a prediction threshold.
\end{enumerate}
\end{thm}
\begin{thm}[Joint information without predictable coordinates]\label{th:info}
For $0<\alpha$ with $a\le a_0<1$,
\begin{align}
 I(B_S;Y)&=\big(m^2/2+o(1)\big)n\alpha,&
 I(H;Y\mid B_S)&=\big((1-m^2)/2+o(1)\big)n\alpha,\label{eq:split}\\
 I(H;Y)&=o(1).\nonumber
\end{align}
For every predetermined $\F$-basis $h_1,\ldots,h_d$ of the shell-label span,
\[
  \sum_{j=1}^d I(C(h_j);Y)=O_{a_0}(a),\qquad
  \sum_{j=1}^d\HH(C(h_j)\mid Y)-\HH(B_S\mid Y)
     =\big(m^2/2+o(1)\big)n\alpha .
\]
The bounds are uniform over the choice of basis, which may depend on $R$, not on $Y$.
\end{thm}
For example, if $\alpha R\to b\in(0,1/(2C_0))$, the information in $B_S$ divided by $R$ tends to $12m^2b$. The sum over its separate basis bits stays bounded. Thus most information consists of dependencies \emph{in the posterior}, rather than improved predictions of its coordinates. The entropy identity does not assert that any given observation reveals a particular parity. A noise-like marginal need not be independent of the variable that generated it.
\par The counting argument below supplies a bound uniform in relation size; the fixed-size input is the theorem of Cohen and Conze~\cite{cc}. Code smoothing by Fourier analysis is classical~\cite{pb}, as are channel comparison~\cite{pw} and high-noise entropy expansions~\cite{pf}. Here the observation sets, ground codes and targets change together, and the thermal field is correlated. The plaquette geometry belongs to the family of fractal-symmetry models in~\cite{dev}; the lattice relations themselves are not the contribution. Related clean simplex codes admit strong decoding results~\cite[Sec.~6]{bhm}. Here the decoder must tolerate the correlated thermal field on a nonperiodic face.
\newpage
\section{Counting relations at all orders}\label{sec:count}
For $h\in F$ let $A_k(h)$ count the $k$-element subsets of \emph{distinct sites} having label sum $h$, and set $W_h(u)=\sum_{k\ge1}A_k(h)u^k$. In particular the empty relation is excluded from $W_0$.
\begin{lem}[Two-scale count]\label{lem:count}
For every $k\ge1$, $A_k(0)\le(C_0L)^k$ and, uniformly for every $h\ne0$,
$A_k(h)\le(16k/L)(C_0L)^k$.
\end{lem}
\begin{proof}
For this count only, draw a ticket by choosing one of six faces and then two independent uniform tangential coordinates in $[-R,R]$. A deterministic choice of incident face for each site embeds the ordered versions of a genuine subset into ordered ticket lists. Thus multiply an iid $k$-ticket probability by $(6L^2)^k/k!$ for an upper bound. Repeated tickets in this enlargement do not give repeated physical data.

First let $k\le L$. Choose the largest dyadic $K\le\sqrt{kL}$, and put $F_K=\F(t^K)$. Reveal each face and its three exponent residues modulo $K$ (Euclidean residues even for negative exponents). Its label is $u_i\lambda_i$, where the residue monomial $u_i$ is known and $0\ne\lambda_i\in F_K$. At each of the three irreducibles $x,y,z$, scalars in $F_K^\times$ have valuation divisible by $K$. In any $b$-dimensional $F_K$-space the attained valuation residues at a given prime number at most $b$: vectors in distinct residues are independent because a nonzero scalar relation would have a unique lowest term. On each face the two tangent residues are independent and have atom masses at most $2/K$. The conditional probability of a fresh direction $u_i$ lying in any past span of dimension $\le k$ is at most $D=(2k/K)^2\le16k/L$.

Given \emph{all} faces and residues, the high lifts are independent across tickets. At least $\lfloor L/K\rfloor^2$ equally likely possibilities per ticket have distinct tangent valuations. A specified scalar thus costs probability at most $P\le(2K/L)^2\le4k/L$. Choose a basis of the unaugmented directions using the residues alone; call its rank $r$. Fix all nonbasis scalars. The sum equation has at most one assignment of the remaining $r$ scalars, even when no solution lies in their supports. Its conditional probability is at most $P^r$.

For $h\ne0$, separately insert the directions one by one into the span \emph{starting with} $h$. On viable tuples $h$ lies in the ordinary span, so this second process ends at rank $r$, having had $k-r+1$ dependent insertions. For a prescribed pattern with $j$ dependent steps the low probability is at most $D^j$, by conditioning only on the past at each step (the span dimension before each step is at most $k$). Restrict afterward to viable tuples; there $r=k+1-j$. Multiply by $P^r$ and sum at most $2^k$ patterns. This gives $2^k(16k/L)^{k+1}$; for $h=0$ start at rank zero and get $2^k(16k/L)^k$. For $k>L$ these bounds are trivial. Multiplication by the ticket factor and $k!\ge(k/\mathrm e)^k$ proves both claims.
\end{proof}
Thus $W_0(\alpha)\le a/(1-a)$ and $W_h(\alpha)\le16a/[L(1-a)^2]$ for $h\ne0$, $a<1$. The extra negative power of $L$ for nonzero $h$ comes from the augmented chain, not from supposing that a typical witness has large minimum weight.
\newpage
\section{Conditional smoothing and coordinate information}\label{sec:smooth}
For a subset $A\subseteq S$, character orthogonality and independent detectors give
\begin{equation}
 \E\Big[T\prod_{v\in A}Y_v\Big]=
 \1_{\{\sum_{v\in A}M_v=1\}}\delta^{|A|}
          \E\Big[H_0\prod_{v\in A}H_v\Big].\label{eq:walsh}
\end{equation}
There is one \emph{joint} thermal moment, not a product of means. On the uniform reference cube let $G(y)=2^n\E[T\1_{\{Y=y\}}]$. Its Walsh coefficients are~\eqref{eq:walsh}. The optimal advantage is $\E_{U_n}|G|/2$ by choosing the sign with larger joint mass at each output, without division at zero-mass atoms. Parseval gives $1/2-r_R\le\sqrt{W_1(\alpha)}/2$.

Condition on $H$ and multiply away its signs. The law of $(T,Y)$ is then, up to a coordinatewise sign translation, the clean central character and the noisy Haar shell. The reference is invariant. The squared nonconstant coefficients are $\alpha^{|A|}$ on zero-sum subsets for the shell, plus the same weights on subsets summing to $1$ for the marked target. Thus, exactly,
\begin{align}
 \chi^2(P_{H,Y}\|P_H\otimes U_n)&=W_0(\alpha),&
 \chi^2(P_{H,T,Y}\|P_H\otimes U_{n+1})&=W_0(\alpha)+W_1(\alpha).\label{eq:chi}
\end{align}
The formula holds patternwise for the conditional law. For a small coefficient $a\le a_0<1$ the bound $W_0\le a/(1-a)$ alone does \emph{not} imply convergence to zero. For each fixed $k$ translate the shell by $(R,R,R)$, clearing denominators. Distinct points give distinct formal exponent vectors, and a relation becomes a reduced $k$-term polynomial vanishing under the substitution $(x,y,z)$. Cohen--Conze~\cite[Theorem~2.6, (36)]{cc}, applied on this translated domain of cardinality $n$ and diameter $O(R)$, gives
\[
 A_k(0)\alpha^k=O_k\!\left(R^{-k/3}(\log R)^{\gamma(k)}\right)=o(1)
 \quad(k\ge3,\ \alpha=O(R^{-1})).
\]
Their proof anchors each connected group of terms at a support point; the domain need not be the filled cube. Orders one and two vanish by the distinct nonzero monomial labels. Now bound the tail by $\sum_{k>K_0}a_0^k$ using Lemma~\ref{lem:count}, then send $K_0\to\infty$. This proves smoothing without claiming that the published bound is uniform in $k$.

\cat{A bound for every parity} For $h\ne0$,
\begin{equation}
 I(C(h);Y)\le(\log 2)W_h(\alpha).\label{eq:bit}
\end{equation}
Give $H$ away; the channel remaining is a product of binary symmetric channels. Replacing one by an erasure channel retaining the input with probability $\alpha$ can only increase information. Indeed for any input chain $V-X-Z$ through the binary symmetric channel, $I(V;Z)\le\delta^2 I(V;X)$: the function $s\mapsto\delta^2 h_2(s)-h_2(p+\delta s)$ is concave, since $(p+\delta s)(1-p-\delta s)\ge s(1-s)$, where $h_2$ is binary entropy. Apply Jensen to the input probabilities given $V$, also conditional on the other outputs in each replacement. The erasure information for Haar inputs is exactly $\log 2$ times the chance the retained binary span contains $h$. A union bound over nonempty retained witnesses gives~\eqref{eq:bit}. This comparison does not simulate the observations from erasures or give a decoder.
\newpage
\section{Where the information goes}\label{sec:where}
Set $Z_v=H_v E_v$. The identity $\HH(Y\mid B_S)=\HH(Z)$ allows for correlations in $H$. Order the sites arbitrarily and put $U_i=\E[H_i\mid Z_{<i}]$. The fresh detector at site $i$ implies $\E[Z_i\mid Z_{<i}]=\delta U_i$. To compute the weak-channel entropy rate uniformly as the shell grows, we need more than pairwise decay. Section~\ref{sec:gas} proves for any finite $F'$ at distance at least $s$ from $i$ that
\begin{equation}
 \sup_{|f|\le1}|\E[(H_i-m) f(H_{F'})]|\le A\exp(-cs).\label{eq:mix}
\end{equation}
The same holds for $Z_{F'}$ by averaging the detector. Split the past into far sites $F'$ at distances $\ge s$ and the remaining near sites $N'$. Set $U_F=\E[H_i\mid Z_{F'}]$. By duality $\E|U_F-m|\le A e^{-cs}$ and its mean squared deviation is at most $2A e^{-cs}$. Set $c(v)=\log2-h_2((1+v)/2)$. Conditional Pinsker for the binary $H_i$, then the capacity bound on the near channels, gives
\[
  \E[(U_i-U_F)^2]\le2 I(H_i;Z_{N'}\mid Z_{F'})
       \le 2|N'|c(\delta).
\]
Indeed given $H_{N'}$, the near outputs have independent fresh noise and are conditionally independent of $H_i,Z_{F'}$; the entropy of their outputs is at most $|N'|\log2$. By orthogonality of conditional-mean increments, $\E[(U_i-m)^2]\le 2A e^{-cs}+2(2s+1)^3 c(\delta)$. With $s=\lceil\log(1/\alpha)\rceil$ this vanishes uniformly in the ordering and radius. The chain rule and $c(v)=v^2/2+O(v^4)$ now yield
\begin{equation}
 n\log2-\HH(Z)=\sum_i\E c(\delta U_i)
     =n\alpha\big(m^2/2+o(1)\big).\label{eq:deficit}
\end{equation}
The uniform estimate avoids differentiating an entropy at fixed dimension before sending the dimension to infinity.

The unconditional deficit $D(P_Y\|U_n)\le\log(1+W_0)\le a/(1-a_0)=o(n\alpha)$. This \emph{relative} bound works even if $n\alpha\to0$. Subtract it from~\eqref{eq:deficit} to obtain the first assertion of~\eqref{eq:split}; subtract $nh_2((1+\delta)/2)$ from $\HH(Z)$ for the second. By the relative entropy chain rule $I(H;Y)\le\log(1+W_0)=o(1)$. All three informations vanish identically at $\delta=0$. Clearing shell labels by $(xyz)^R$ gives polynomials of degree $\le8R$, so $d\le8R+1$. Sum~\eqref{eq:bit} over any basis to get the $O(a)$ bound. Its prior bits are independent and encode $B_S$ bijectively; subtract their marginal informations from $I(B_S;Y)$ to obtain their posterior total correlation. This proves Theorem~\ref{th:info}.

\cat{Detection is not prediction} Maximize the correlation $\sum_v Y_v b_v$ over all admissible clean words $b$. Under $U_n$, exceeding $(m-\epsilon)\delta n$ has probability at most $2^{8R+1}\exp[-(m-\epsilon)^2\alpha n/2]$ by Hoeffding. Under the physical law the true word is included;~\eqref{eq:mix} gives variance $O(1/n)$ for the mean of $H$ on $S$ by summable covariances. Except with probability $o(1)$ that mean is at least $m-\epsilon/2$; the detector score then misses the cutoff with probability at most $e^{-\epsilon^2\alpha n/8}$. Choosing $\epsilon>0$ small proves Theorem~\ref{th:scale}(3), without identifying the maximizing word.
\newpage
\section{The selected thermal state}\label{sec:gas}
Dilute hard-core gases and their mixing estimates have a substantial literature; see, for example,~\cite{ffg}. We give the construction because both the weak-channel slope and the decoder depend on what can be asserted about \emph{sets} of thermal errors. Represent spin flips as binary bits. The two translated checks have Laurent symbols $f=1+X+Y$, $g=1+XY+Z$; a violation costs $u=\exp(-2\beta J)$ in Boltzmann weight. For the finite-support syndrome map write $F_*,G_*$ for the reflected symbols (using all exponents negated). If $(A,B)$ is a syndrome, $G_* A+F_* B=0$. Make a graph on its active typed vertices by joining any two appearing in the same coefficient equation of this compatibility identity. Its ambient degree and edge length are bounded.
\par An isolated finite compatible component of mass $s=|A|+|B|$ has a unique finite filling $h$: $(A,B)=(F_*h,G_*h)$. Indeed the two symbols are coprime in the Laurent unique factorization domain (before reflection $f$ eliminates $Y$ and does not divide $g$). Divisibility and cancellation give the claim. In each coordinate, minimum and maximum exponents add under multiplication, by treating the other variables as coefficients in a domain. Hence the filling as well as the connected support lies in a box of radius $O(s)$ about a root. There are at most $D^s$ connected typed supports of mass $s$ containing a given root, by tracing a spanning tree in the bounded-degree graph. We increase $D$ to absorb constants below.
\par On the torus of period $N=2^j-1$, call components of mass $<\ell=\lfloor N^{1/3}\rfloor$ small. For large $N$ a connected small component lifts consistently with its incident equations and fills in ordinary space: all coordinates on its rooted tree and every possible closing edge fit within $O(\ell)\ll N$. After subtracting all small fillings, the remaining \emph{union} of large components is realizable even when an individual wrapping component is not. For each specified realizable union of total mass $s$, subtract one fixed spin preimage. For configurations containing precisely these large components this injects into the unrestricted system and costs $u^s$. Counting collections of rooted connected components gives total bad probability at most
\[
 \exp\!\left(2N^3\sum_{s\ge\ell}(Du)^s\right)-1=o_N(1).
\]
Here and below choose $u$ sufficiently small. Conditioned on no such component, every nontouching collection of small compatible components gives a syndrome, with uniform spin fiber a coset of the periodic kernel. Nonoverlap and nontouching refer to the equation graph. Summing the unique fillings and an independent uniform kernel element thus describes the conditional law exactly. The collection has weight proportional to $\prod_\gamma u^{s_\gamma}$, so deleting prescribed compatible objects gives their joint occupancy probability at most this product.
\par The infinite ground-label space is the Laurent quotient by $(f,g)$: elimination gives the ring generated by $t,1+t,1+t+t^2$ and their inverses. On each finite set the periodic kernels converge to its Haar restrictions. Indeed the ideal relations hold on every torus. For each parity outside the ideal its label is a nonzero rational function; choose $t_0\in\mathbb F_{2^j}$ avoiding all poles, zeros of the three units and zeros of these finitely many parities for large $j$. A binary functional on the finite field nonzero on the desired value gives a periodic ground configuration: the units have orders dividing $2^j-1$. Thus no extra relation survives on the fixed set; a uniform finite kernel projects uniformly onto its image.
\newpage
\subsection*{Local convergence, decay and dense planar faults}
Draw two independent copies of the small gas and give their objects different colors. Join opposite colors when their objects conflict, including identical placements. Swapping colors in any color-invariant selection of entire connected components preserves the joint weight. Mark an object at a site when its \emph{filling} reaches that site. A chain of conflicts from $i$ to a set at distance $s$ has total mass $M\ge c s$: filling radii and the distance between successive roots are bounded by constants times the adjacent masses. Rooted at $i$, there are at most $D_1^M$ colored paths of mass $M$. Indeed sum over compositions of $M$, shapes, colors and root displacements: the first root lies within $O(m_1)$, later ones within $O(m_j+m_{j+1})$; the product of these polynomial position counts is exponential in $M$. A simple path has distinct objects in each copy, so deletion bounds its probability by $u^M$. The bridge probability is $\le A e^{-cs}$, with \emph{no factor for the size of the far set}.
\par For local convergence compare one torus gas with an independent restricted gas allowing only species supported inside a fixed box. They agree in activity on common species. Exchange components marked in the observation set unless they contain an excluded species. If the observed projections are not exchanged, a path from that set must reach the outside, or contain a species spanning that distance. Its probability is bounded as above with the number of starting sites as prefactor. The restricted gas is the same for all large tori at fixed box, so finite marginals are Cauchy as the box expands. This proves the stated local product decomposition after the bad probability is removed. The Gibbs conditional identities pass to the limit on cylinder tests by the finite range. The correction at a site is the parity of its covering fillings; the summed occupancy estimate is $O(\sum_s(D_2u)^s)$, hence $m>0$.

For~\eqref{eq:mix} in two full copies swap the components marked at $i$. In the absence of a bridge, the two local correction signs exchange while neither far vector changes. The two-copy covariance identity proves~\eqref{eq:mix}. The same coupling swaps whole thermal vectors on a set $V$ at cost $A|V|e^{-cs}$ in total variation against the product with a set at distance $s$: compare the swapped-first pair with the independent pair using the second copy for $V$. The properties pass to the local limit. For a sign decision $d$ using any shell subset, average $C(1)d$ over the clean field and detector noise conditional on the shell correction, then apply~\eqref{eq:mix} at zero:
\begin{equation}
 \big|\Prob(d\ne T)-q-m\Prob(d\ne C(1))\big|\le A e^{-cR}.\label{eq:transfer}
\end{equation}
This allows a slight finite-radius improvement over $q$; it is not a hard lower bound.

\cat{A planar contest} For any prescribed $B_0<\infty$, at sufficiently low fixed temperature a deterministic planar set $E$ of $w\ge1$ sites has at least $w/4$ bad thermal signs with probability $\le e^{-B_0\sqrt w}$. Indeed, $a_\gamma=|E\cap\operatorname{supp}h_\gamma|\le\min(w,C^2s_\gamma^2)\le C s_\gamma\sqrt w$. The fault count is bounded by $Z'=\sum_{\rm occ}a_\gamma$. Expand $\exp(\lambda Z')$ as a product of $1+\1_{\rm occ}(e^{\lambda a_\gamma}-1)$ and apply deletion termwise. For $\lambda=8B_0/\sqrt w$, the log moment is at most $\lambda w\sum_{s\ge1}(D_2u e^{8CB_0})^s\le\lambda w/8$, by counting species that hit each site. Markov's inequality yields the claim. Otherwise the detector score aligned with the true clean word on $E$ has conditional mean at least $\delta w/2$, with independent bounded summands. The probability a competitor differing on $E$ wins or ties is at most $e^{-\alpha w/8}+e^{-B_0\sqrt w}$.
\newpage
\section{An open-face decoder at inverse radius}\label{sec:face}
On the negative $y$ face, write the clean bit, additively, as $\ell(x^i z^j)$, using the translated functional $\ell(P)$ for the sign $C(y^{-R}P)=(-1)^{\ell(P)}$. The bit to learn is $\ell(y^R)$. Two distinct properties are needed: a summable count of all nearby competing words, and superlinear distance only for a change of the bit we want.
\begin{lem}[Partition bound for an open triangle]\label{lem:tri}
Let $T_N=\{(i,j)\in\mathbb N_0^2:i+2j\le N\}$, $N_s=4\cdot2^s-3$. Evaluate all binary linear forms on $\F[t]_{\le N}$ on the columns $x^iz^j$, $(i,j)\in T_N$. If $w$ is word weight, for an absolute constant $x_*$,
\[
 P_s(\tau):=\sum_{\text{nonzero words}}e^{-\tau w}\le1
       \qquad(\tau\ge x_*/2^s).
\]
\end{lem}
\begin{proof}
The bottom row determines the form. Every nonzero word has $w\ge(N+1)/16$. Indeed each successive row is the sum of triples of consecutive entries of its predecessor. If the first $\lceil N/4\rceil$ rows are live this suffices; otherwise the last live row before a zero has length $\ge N/2$, with every consecutive triple summing to zero. It is a nonzero three-periodic row and has at least one nonzero in each full triple. Small $N<16$ follow from $w\ge1$.

At $N=2M+3$ the four parity classes contain disjoint translated copies of $2T_M$. Write $X'=t^2$. For the four factors $1,t,z,tz$, the respective columns in the basis $(1,t)$ over $\F(X')$ are
\[
 (1,0),\ (0,1),\ (1+X',1),\ (X',1+X').
\]
Each child records its functional on degrees $\le M$ in the coarse variable, and the parent corresponds to two functionals on degrees $\le M+1$. Any two children determine their parent with multiplicity at most 16: their determinants $\Delta$ are nonzero, and on the homogeneous kernel the adjugate identities force both functionals to vanish on $\Delta Q$ for $\deg Q\le M-1$. The entries of the matrix have degree $\le1$, so these tests are available. This subspace has dimension $M$, leaving at most two binary dimensions per functional.

For four nonzero children, apply Cauchy--Schwarz between two pairs to the product of their exponential weights; each pair has at most 16 preimages, costing $16P_{s-1}(2\tau)^2$. For exactly one zero, specify its place and apply H\"older to the other three, each with multiplicity at most 16 when the zero is fixed. At least two zeros allow at most $6\cdot16$ parents; nonzero parents still pay the full linear weight. Thus
\[
 P_s(\tau)\le16P_{s-1}(2\tau)^2+64P_{s-1}(3\tau)
                         +96e^{-\tau(N_s+1)/16}.
\]
Inductively $P_s(x/2^s)\le e^{-x/32}$ for $x\ge x_*$: $P_0(x)\le3e^{-x}$, and division by $e^{-x/32}$ in the recurrence costs at most $16e^{-x/32}+64e^{-x/64}+96e^{-3x/32}\le1$ for large $x$. The small boundary modes are retained, not counted as errors automatically.
\end{proof}
\newpage
\subsection*{Changing an interior bit and placing the triangles}
\begin{lem}[Interior distance]\label{lem:dist}
If a binary form $\ell$ on $F$ has $\ell(y^r)=1$, it is nonzero on at least $(r/64)^d$ columns $x^i z^j$ with $|i|,|j|\le\lfloor3r/4\rfloor$, for $r\ge64$ and $d=\log_2 3>1$.
\end{lem}
\begin{proof}
In the four columns of the previous proof let $X'=t^2$ and $Z'=z^2=1+X'+X'^2$. The six pair determinants, in order, are $1,1,1+X',1+X',X',Z'$. Express $y^{2+e}$, $e=0,1$, using any chosen pair. Its column is $(1+X')(1,e)$, canceling the only disallowed denominator $1+X'$. The Cramer numerators have degree at most two. Each coefficient is a sum of $X'^a Z'^b$ with $-1\le a\le2$, $-1\le b\le0$. At a live node $\ell(x^I z^J y^{sN})=1$ of dyadic scale $s$, write $N=2+e+2N'$ when $N\ge2$. Raise each pair identity to power $s$ and multiply by $x^I z^J y^{2sN'}$. In every pair at least one parity class has a live term. Thus at least three of four residues modulo $2s$ extend each live residue modulo $s$, with shifts of absolute size at most $5s$. Keep distinct residues, one live representative apiece.
\par Starting from $(0,0),s=1,N=r$, the residual exponent is $N_s=\lfloor(r+2)/s\rfloor-2$, and offsets are at most $5(s-1)$. Stop at the largest dyadic $K\le r/32$. Finish by expanding $y^{N_K}=(x+z)^{\lfloor N_K/2\rfloor}(1+x)^{N_K\bmod2}$. A nonzero term remains in each residue. Final offsets have absolute size at most $5(K-1)+K\lceil N_K/2\rceil\le3r/4$. There are $K^d\ge(r/64)^d$ residues.
\end{proof}
\cat{Assembly} Set $r=\lfloor R/100\rfloor$. Expanding $y^{R-r}$ as above writes $y^R$ as at most $2(R+1)$ terms $x^I z^J y^r$, $0\le I,J\le R/2+1$. For each term translate $T_{N_s}$ by $(I-r,J-r)$, choosing the smallest $N_s\ge6r$, hence $N_s\le12r+3$. These triangles lie on the actual negative face inside $[-R,R]^2$. Each contains the square of Lemma~\ref{lem:dist} about $(I,J)$: the shifted coordinates are nonnegative and their weighted sum is at most $21r/4$. The target relative to the lower corner is $x^r z^r y^r$ of degree $4r\le N_s$. Every opposite-bit difference extends to a field functional; translating it gives a form nonzero on $y^r$. Consequently its triangle weight $w$ is at least $w_0=(r/64)^d$.

Use the bit of a nearest clean triangle word, with arbitrary fixed ties. For each opposite competitor use the planar contest bound. Split both exponents in half and sum one half using $P_s(\alpha/16)\le1$ and $P_s(B_0/[2(N_s+1)])\le1$, since $\sqrt w\ge w/(N_s+1)$. These hold for $\alpha R\ge C_1$ and a fixed sufficiently large $B_0$, hence at one sufficiently low fixed temperature. XOR the sub-bit decisions. Their errors need not be independent: a union bound gives the clean-center error
\begin{equation}
 2(R+1)\{\exp(-c\alpha R^d)+\exp(-c'R^{d/2})\}=o(1).\label{eq:decode}
\end{equation}
Using this decision on $T$ costs at most $q+o(1)$;~\eqref{eq:transfer} bounds every full-shell rule below by $q-O(e^{-cR})$. Together with the small-bias converse this completes Theorem~\ref{th:scale}. Better detectors can be independently degraded; the finite-radius minimum for a fixed tolerance is well defined for large $R$ by continuity.
\newpage
\section{Why the faces cannot be treated separately}\label{sec:orient}
\cat{Two individually blind positive faces} A single positive face is exactly independent of $T$, even with perfect detectors. At its normal irreducible all its labels have positive valuation, while the center has valuation zero. Haar independence still applies after giving away $H$. Yet the positive $x$ and positive $y$ faces jointly attain $q+o(1)$ at $\alpha R\ge C$ on every radius. Here is a construction using only the decoder just proved.
\par Let $h=\lfloor2R/3\rfloor$, $s=\lfloor R/16\rfloor$, $A=R+h+s$ and $D=(xyz)^h$. Use virtual $x$- and $y$-normal faces at $R+s$ with tangents in $[-h,h]$. After multiplication by $D$ their label spans are $x^A\F[t]_{\le6h}$ and $y^A\F[t]_{\le6h}$: the tangent monomials have monic representatives at every degree up to $6h$. Since $x^A,y^A$ are coprime and $4h=\deg D<2A$, Euclidean division gives $D=x^A P+y^A Q$ with both degrees $<A\le6h+1$. Choose at most one tangent column per degree to express each polynomial. The center is thus a parity of $O(R)$ virtual bits. A physical positive panel is a negative face at distance $s$ from its virtual bit; interchange of $x,y$ preserves both interactions. Tangent margin $h+s\le R$ keeps each patch on the actual face. Bound~\eqref{eq:decode} and a union bound give vanishing error for this parity. No sensor reads a virtual site.

\cat{Opposite $z$ faces share one clean bit} Normalize all labels by the monomial at the northeast corner $c$ of the negative $z$ face. Write $w=1/t$, $d=(xy)^{-1}=w^2/(1+w)$, $g=1+d$ and $K=C(g^{2R})$ in this normalized Haar coordinate system. The lower panel has labels $P_{uv}=x^{-u}y^{-v}$, $0\le u,v\le2R$, upper panel labels $g^{2R} x^i y^j$, $0\le i,j\le2R$, and the center has label $g^R$. Clearing by $(xy)^{2R}$ gives the lower and upper spans $\F[t]_{\le4R}$ and $z^{2R}\F[t]_{\le4R}$. Indeed $x^iy^j$ supplies a monic representative in each degree. Their intersection is exactly the line through $z^{2R}$ by degree. Knowing $K$ makes the remaining \emph{clean} upper coordinates uninformative about the lower ones. It does not separate the thermal fields.

\cat{A low binary digit bounds capacity} Let $b=2^{v_2(R)}$, the largest power of two dividing $R$, and $n_*=2b$. Grant $H$ and the whole clean upper panel, hence just $K$ is needed in addition to the lower data. Multiply the clean target and the noisy corner by $K$; their new labels are $F_*=g^R+g^{2R}$ and $1+g^{2R}$, of $w$-orders $n_*$ and $2n_*$ respectively. This follows by Frobenius and oddness of $R/b$. All remaining labels have positive order, so $K$ is independent of them. Grant the space of clean signs of order $\ge n_*+1$. Only noisy labels $P_{uv}$ with $1\le u+v\le n_*$ are still needed.

Translate this last experiment by $w^i$ for $1\le i\le M$. Let $G_i$ be the clean signs of order $\ge n_*+i+1$, $t_i=C(w^iF_*)$, and $Y'$ the noisy union of the translated triangles, sharing repeated sites. Haar invariance gives the same information bound at each step; $t_i$ is independent of $G_i$, while $(G_i,t_i)$ is measurable in $G_{i-1}$. By the chain rule the original information is at most $I(G_{i-1};Y')-I(G_i;Y')$. The union uses at most $(M+n_*+1)(n_*+1)$ independent channels; summing, dividing by $M$ and letting $M\to\infty$ gives $I(T;Y_{z\pm})\le(2b+1)c(\delta)$. In particular if $\alpha b\to0$ the two-panel risk tends to $1/2$, even when $\alpha R$ grows.
\newpage
\subsection*{A singular distribution of opposite-panel risks}
We give the fixed-detector contrast for $0<\delta<1$. Write $r_R^{\pm}$ for the physical risk on the opposite $z$ panels. Then there is a continuous $f_\delta:\Z_2\to[q,1/2]$ with $r_R^{\pm}-f_\delta(R)\to0$. Its image is infinite and has upper box dimension zero. Uniform sampling of ordinary radii $1,\ldots,N$ gives in the limit the pushforward of Haar measure on $\Z_2$ under $f_\delta$, singular with respect to Lebesgue measure; $q$ lies in its support but has no atom there. Here $\Z_2$ specifies consistent low binary digits, not residues taken after averaging the observations.

Let $D_R$ be the observed lower panel translated so its northeast corner $c$ is the origin, \emph{with that corner removed}. In the common stationary coupling $D_R$ increases to the observed punctured quadrant $D_\infty$ (we use the same symbols for their sigma fields). For $j\ge0$ let $W_j=C(g^j+1)$, the product of clean diagonal signs at offsets $(-l,-l)$ for the nonzero binary submasks $l$ of $j$. Then $C(g^R)=K W_R W_{2R}$ and $C(1)=K W_{2R}$ in the corner's coordinates; the latter sign is the lower corner, not the unshifted target.

\cat{Estimating a missing finite factor} At any of these anchors with $l\le2R$ the northeast square of positive displacements up to $l/2$ fits and misses the removed corner. For each fixed $k>1$ the clean anchor can be estimated with error $C_k(1+l)^{-k}$. To verify this take dyadic spacing $s\asymp A\log(2+l)$, rounded upward. A pair at offsets $(a,0),(0,a)$ repairs its base exactly when clean, for any dyadic $a$ since $x^a+y^a=1$. Use top scales $a_j=2^{K_0+2+j}s$ with $2a_j\le l/2$. Repair each of those two sites by majority of $K_0$ disjoint pairs at scales $2^i s$, $0\le i<K_0$; combine the two repaired signs for a top vote. All leaves are distinct: the inner displacements are below the first top scale divided by four. There are $O(K_0\log l)$ leaves at spacing $\ge s$. Their thermal law is within $O(K_0\log l\, e^{-cs})$ in total variation of the product marginals by telescoping the single-site versus set coupling of Section~\ref{sec:gas}. In the product comparison each inner pair has bias $(m\delta)^2$, so its majority errs with probability $\epsilon$ as small as desired by fixing $K_0$. There are $(1+o(1))\log_2 l$ independent top votes conditional on the word. Their majority fails with probability at most $2^j(2\epsilon)^{j/2}$ for $j$ votes. Choose first $K_0$, then $A$, for the desired power. The same repair with an available northeast square of side comparable to $R$ estimates $K$ at the southwest corner of the upper panel with $o(1)$ error.

\cat{The two posterior signals} The two thermal panels can be replaced by independent vectors with their respective marginal laws at cost $O(R^2e^{-cR})$ in total variation by Section~\ref{sec:gas}. In that experiment the clean-span intersection makes the upper data dispensable if $K$ is supplied; estimating $K$ from the upper panel costs $o(1)$ in the reverse comparison. With $K$ supplied the target is $X=W_RW_{2R}$ and the additional corner read is an independent detector applied to $Z=W_{2R}H_c$. The shared sign $K$ itself is independent of the positive-order labels, $H$ and the detectors. Given $D_R$, let $u=\E[X\mid D_R]$, $v=\E[XZ\mid D_R]$. The two signed target masses for observed corner $y=\pm1$ are $(u+y\delta v)/2$; their absolute sum is $\max(|u|,\delta|v|)$. Thus $1/2-r_R^{\pm}=(m/2)\E\max(|u|,\delta|v|)+o(1)$ by~\eqref{eq:transfer}. The maximum is taken \emph{before} averaging over the punctured data.
\newpage
\cat{Taking the digit limit} For $a\in\Z_2$ and $L_0\ge1$, let $W_{a,L_0}$ denote the finite product of the same clean quadrant signs with $1\le l<L_0$ a submask of $a$. Define
\[
 B_{L_0}(a)=\E\max\!\left(
 \left|\E[W_{a,L_0} W_{2a,L_0}\mid D_\infty]\right|,\;
 \delta\left|\E[W_{a,L_0}H_c\mid D_\infty]\right|\right).
\]
Multiplication of a posterior by a data-measurable sign does not change its absolute value. Replacing a hidden multiplier by such a sign with error $\eta$ changes the absolute posterior in $L^1$ by at most $2\eta$. Estimate every factor discarded at offsets $l\ge L_0$, using the preceding repair separately in each product. The sum of their error probabilities is $O_k(L_0^{1-k})$, uniformly in the submasks and in larger finite cutoffs, even at the moving lower edge. The same holds on the infinite quadrant. The maximum is Lipschitz in its two coordinates. Consequently $B_{L_0}$ converges uniformly to $B(a)$, with error $O_k(L_0^{1-k})$ for each fixed $k>1$. We have taken a limit of finite decision values, not an infinite product of hidden fair signs.
\par Along any $R_j\to\infty$ with $R_j\to a$ in $\Z_2$, the truncated lists for $R_j,2R_j$ stabilize. The two finite-target conditional expectations then converge in $L^1$ by martingale convergence on the punctured squares. Taking $L_0\to\infty$ yields $f_\delta(a)=(1-m B(a))/2$. At $L_0=2^s$ only the low $s$ digits affect $B_{L_0}$, so $f_\delta$ is continuous with oscillation $O_k(2^{-(k-1)s})$ per residue class. Compactness now gives $r_R^{\pm}-f_\delta(R)\to0$ on all ordinary radii. The image is covered by $2^s$ intervals of this length, giving upper box dimension at most $1/(k-1)$ for each $k$ and hence zero. Equidistribution in each fixed residue class identifies the limiting measure and all of its support.

At $a=0$ the empty products give $B(0)=1$. If $a\ne0$, $b=2^{v_2(a)}$ is fixed on every sufficiently close ordinary radius. On lower labels take the linear functional extracting the $w^{2b}$ coefficient at $w=0$. It flips $g^R$, annihilates the shared $g^{2R}$, and so can be extended by zero on the upper span. It changes only lower sites with $u+v\le2b$, at most $(2b+1)^2$ of them. Give the thermal field and the clean word modulo this flip to the observer predicting the clean center. The remaining two branches are equiprobable. Their detector distributions have squared affinity at least $(1-\alpha)^{(2b+1)^2}$, hence binary error at least one quarter of this number by Cauchy--Schwarz. Transfer~\eqref{eq:transfer} gives $f_\delta(a)>q$. Thus zero is the unique minimizing germ, not an isolated point of the image: $2^s\to0$ through nonzero germs with risks strictly above $q$. Infinitely many different risks occur, and the Haar mass of the minimizing germ is zero. Therefore, at fixed detector quality, $r_R^{\pm}\to q$ along a divergent radius sequence if and only if $2^{v_2(R)}\to\infty$. This singular law concerns two faces at fixed $0<\delta<1$; it is not the full-shell threshold at varying $\delta$.

A second flip explains a contrast at vanishing detector bias. In the cleared lower span take the $t^{4R}$ coefficient and on the upper span take $z^{2R}P\mapsto P(0)$. They agree on the common line, flip the monic center $z^R(xy)^R$, and change only the lower northeast corner and the upper line $i=0$: $2R+2$ readings. The same binary comparison yields
\[
 r_R^{\pm}-q\ \ge\ (m/4)(1-\alpha)^{2R+2}-A e^{-cR}.
\]
No bounded $\alpha R$ makes the two opposite panels reach $q$ asymptotically, even on dyadic radii; the perpendicular pair does reach it for a sufficiently large fixed $\alpha R$.

\cat{What remains undetermined} The coefficient band between the two parts of Theorem~\ref{th:scale} is open. In particular the proof identifies neither a limiting risk curve in that band nor the coefficient for testing the shell alone. Reaching $q$ asymptotically is not the same as beating $q$ at each finite radius and fixed nonzero detector crossover. The results do not address arbitrary Gibbs states, nonequilibrium sampling or decoder running time.
\newpage
\section*{A finite witness and the scope of verification}\small
The shell count is an averaged statement about a large observation set. It does not mean that all end caps are redundant once lateral data have been fixed. Here is a five-site example on every dyadic radius $R=2^j$. In coordinates translated by $(R,R,R)$, take the sites
\[
 R(1,1,0),\quad R(1,1,2),\quad R(0,0,0),\quad R(0,1,2),\quad R(2,0,2).
\]
The first two are strict $z$-cap sites; the remaining three belong to lateral faces. The cleared center is $R(1,1,1)$. For $R=1$ the exponents of the nonzero coefficients of the five polynomials are, respectively,
\[
 \{1,2\},\quad\{1,2,3,4,5,6\},\quad\{0\},\quad
 \{0,1,2,3,4,5\},\quad\{2,4,6\}.
\]
Their binary sum has support $\{1,4\}$, the center polynomial. Coefficients of degrees $0,1,3,4,6$ determine the five multipliers uniquely (binary row reduction); hence every one is needed on this puncture. Raising all expressions to $2^j$ preserves and reflects binary relations by Frobenius injectivity. This gives an infinite family of exact \emph{finite} tests, not a typical retained-mask statement or a thermal decoder.

\cat{Machine-checked statements} The accompanying Lean sources check the following finite parts; all named declarations use namespace \texttt{U1}. The analytical proofs in the paper do not rely on numerical simulations.
\begin{itemize}[leftmargin=1.4em,label=$\bullet$]
\item \texttt{pivot\_unique}, \texttt{support\_card\_le\_one}, \texttt{augmented\_nullity} and \texttt{outside\_has\_no\_extra}: independent pivots leave at most one supported lift, and augmented span insertion counts the extra dependence precisely in the case used in Lemma~\ref{lem:count}.
\item \texttt{marked\_formula}, \texttt{detector\_monomial}, \texttt{signed\_mass\_advantage} and \texttt{postread\_advantage}: finite character cancellation with a shared thermal state, the detector moment, the optimal binary signed mass, and the pointwise two-mass maximum.
\item \texttt{common\_key}, \texttt{puncture\_target\_iff}, \texttt{dyadic\_puncture\_iff}: the actual polynomial cap-span intersection, unique five-site solution, and its dyadic lifts.
\end{itemize}
The field-valuation estimates, counting probabilities, published fixed-order theorem, Gibbs construction, partition and distance estimates, physical decoders, entropy asymptotics and $2$-adic limits are mathematical arguments, not machine-verified by these files.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-12-000009&version=1}{joint Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1398}{merged Lean Pool PR~\#1398} cover seven statements. They include Theorem~1(1)--(2), the inverse-radius bias scale with its open-face decoder, and the fixed-detector two-adic opposite-panel Bayes-risk law, singular limiting distribution, and arithmetic recovery criterion, with one shared profile witness for the opposite-panel results. Theorem~1(3), Theorem~2, and the separate varying-bias and perpendicular-panel results remain outside this coverage.
\par


\begin{thebibliography}{9}\footnotesize\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{cc} G. Cohen and J.-P. Conze, \emph{Almost mixing of all orders and CLT for some $\Z^d$-actions on subgroups of $\mathbb F_p^{\Z^d}$}, Thm.~2.6 (2016). \href{https://arxiv.org/abs/1609.06484}{arXiv:1609.06484}.
\bibitem{dev} T. Devakul, Y. You, F. J. Burnell and S. L. Sondhi, \emph{Fractal symmetric phases of matter}, SciPost Phys. 6, 007 (2019). \href{https://arxiv.org/abs/1805.04097}{arXiv:1805.04097}.
\bibitem{pb} M. Pathegama and A. Barg, \emph{Smoothing of binary codes, uniform distributions, and applications}, Entropy 25, 1515 (2023). \href{https://doi.org/10.3390/e25111515}{doi:10.3390/e25111515}.
\bibitem{pf} H. D. Pfister, \emph{The capacity of finite-state channels in the high-noise regime} (2010). \href{https://arxiv.org/abs/1001.1214}{arXiv:1001.1214}.
\bibitem{pw} Y. Polyanskiy and Y. Wu, \emph{Application of information-percolation method to reconstruction problems on graphs}, Math. Stat. Learn. 2, 1--24 (2019). \href{https://arxiv.org/abs/1806.04195}{arXiv:1806.04195}.
\bibitem{bhm} L. Bartholdi, I. Hartarsky and I. Mitrofanov, \emph{Super-Arrhenius relaxation of the triangular plaquette model in any dimension}, Sec.~6 (2026). \href{https://arxiv.org/abs/2606.16259}{arXiv:2606.16259}.
\bibitem{ffg} R. Fern\'andez, P. A. Ferrari and N. L. Garcia, \emph{Loss network representation of Peierls contours}, Ann. Probab. 29, 902--937 (2001). \href{https://arxiv.org/abs/math/9806131}{arXiv:math/9806131}.
\end{thebibliography}
\end{document}